\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=0.98in,top=0.9in,bottom=0.91in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,tabularx,array,enumitem}
\usepackage{tikz,xcolor,graphicx,caption,fancyhdr,needspace,placeins}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{163746}
\definecolor{accent}{HTML}{166E6E}
\definecolor{rust}{HTML}{A54E36}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true,pdfborder={0 0 0}]{hyperref}
\hypersetup{pdftitle={Factor-of-iid four-colourings of square-lattice percolation maps},pdfsubject={Proposed proofs in measurable combinatorics},pdfauthor={Proofs and People project draft}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\begin{document}
\thispagestyle{plain}
{\color{accent}\sffamily\small\bfseries PROOFS \& PEOPLE\enspace /\enspace PROPOSED PROOF}\par
\vspace{.6em}
{\color{ink}\raggedright\fontsize{24}{27}\selectfont\bfseries Factor-of-iid four-colourings of square-lattice percolation maps\par}
\vspace{.4em}
{\small 23 November 2026}\par
\vspace{.55em}\hrule\vspace{.65em}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000040}{\underline{Proofs and People project P000040}} to join the team or volunteer to coordinate it.\par}\medskip

Contract each open cluster of square-lattice Bernoulli bond percolation and join distinct clusters that touch. At $p=1/2$ we construct a finitary factor-of-iid four-colouring with a polynomial coding-radius tail. Below criticality we give a four-colouring on an explicit interval and an exponential coding tail on a smaller interval. A local $K_4$ makes the chromatic bounds sharp. A countable-palette rule can attain the exact cluster-radius lower bound, whereas a four-colour rule must also see every cluster adjacent to its root cluster. Intermediate subcritical parameters, including $p=1/3$, remain open here \cite[Question~6.6]{hst}.\par

\paragraph{Parameter ranges.} Write $s_c=p_c^{\mathrm{site}}(\mathbb Z^2)$ and let $p_\star$ be the unique root in $(0,1/2)$ of
\[
       (1-p)^4+\tfrac14[p(1-p)^3]^4=s_c .
\]
For the simple graph $Q_p$ of adjacent open clusters the conclusions are as follows.
\begin{center}
\begin{tabularx}{.96\linewidth}{@{}l l X@{}}
\toprule
Bond parameter & $\chi_{\rm FIID}(Q_p)$ & Reason\\\midrule
$p=0$ & $3$ & Ordinary square lattice \cite{hsw}.\\
$0<p\le p_\star$ & $4$ & Same-parity circuits and planar contraction (\S\ref{sec:diagonal}).\\
$p_\star<p<1/2$ & $4$ or $5$ & A finite $K_4$ witness and the upper bound of \cite{hst}.\\
$p=1/2$ & $4$ & Finite blocks and a finitary construction (\S\ref{sec:coding}).\\
$1/2<p<1$ & $4$ & Upper bound of \cite{hst} and the $K_4$ witness.\\
$p=1$ & $1$ & A single cluster.\\\bottomrule
\end{tabularx}
\end{center}
\noindent The published bound $s_c\le0.666894$ gives $p_\star>0.0963231$ \cite{WO}. Substituting Jacobsen's numerical estimate gives $p_\star\approx0.12256488$ \cite{jacobsen}. The defining function is strictly decreasing, with derivative $-4(1-p)^3+p^3(1-p)^{11}(1-4p)$.

\par\FloatBarrier\Needspace{8\baselineskip}

\section[Colouring through finite blocks]{Colouring through finite blocks at criticality}\label{sec:blocks}
\begingroup

\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}

\newcommand{\fiid}{\mathrm{fiid}}

Let $Q_p$ be the quotient of the square lattice by the open clusters of Bernoulli bond percolation at density $p$. Two different clusters are adjacent in $Q_p$ when a lattice edge joins them. As in Hsu, Sium and Thornton \cite[Definition~3.2]{hst}, a factor-of-iid colouring is an equivariant measurable rule on iid lattice labels that gives all vertices of an open cluster the same colour and gives adjacent distinct clusters different colours. The edge labels specify percolation by thresholding at $p$, and independent uniform vertex labels are also available. Our construction is equivariant under all lattice automorphisms.

\begin{theorem}\label{blocks:thm:critical}
\[
\chi_{\fiid}(Q_{1/2})=4.
\]
Together with the supercritical upper bound of Hsu, Sium and Thornton, this gives $\chi_{\fiid}(Q_p)=4$ for every $1/2\le p<1$.
\end{theorem}

Hsu, Sium and Thornton give a five-colour bound at and below criticality and a four-colour bound above it \cite[Theorem~1.1]{hst}. Their Question~6.6 asks whether four colours suffice at and below criticality. The proof of Theorem~\ref{blocks:thm:critical} uses the finite clusters and surrounding open circuits specific to the critical point. Sections~\ref{sec:sparse} and~\ref{sec:diagonal} treat a subcritical interval by separate constructions.

\subsection{Colouring through finite blocks}

A \emph{block} of a connected graph is a maximal 2-connected subgraph or a bridge with its endpoints. The incidence graph whose nodes are the original vertices and the blocks, with a vertex joined to the blocks containing it, is a tree. The vertices belonging to only one block are leaves of this incidence tree.

\begin{lemma}\label{blocks:lem:glue}
Let $q\ge3$. Every infinite, connected, locally finite, one-ended graph $H$ whose blocks are finite and $q$-colourable has an automorphism-equivariant factor-of-iid proper $q$-colouring. The rule can be taken measurably and uniformly in $H$.
\end{lemma}

\begin{proof}
The incidence tree is locally finite, as each block is finite and each vertex meets finitely many blocks. It has one end because two infinite branches separated by deleting a node would give two infinite parts of $H$ separated by deleting the corresponding vertex or finite block. Thus each block $B$ has a unique vertex $a_B$ incident with it in the direction of the end. Conversely, each vertex $v$ has a unique incident block towards the end. Write $B(v)$ for it and $p(v)=a_{B(v)}$ for the next vertex towards the end. Starting at any $v$, the successive blocks along this ray are distinct.

Split the iid labels into independent coordinates, using one coordinate to order the vertices by distinct continuous marks. Given this order, choose in every block $B$ the lexicographically first proper reference colouring $h_B:V(B)\to[q]$. We can use fresh randomness independently for each block by the following assignment. Assign the block to its least marked vertex, order the finitely many blocks assigned to each vertex by their sorted lists of marks, and use a separate stream of fresh coordinates for each list position. Conditional on the ordering marks these streams are independent. All operations are equivariant. The finite blocks are measurably identifiable (membership of two edges in the same nontrivial block is witnessed by a common finite cycle). The direction of the end is identifiable by testing which complementary component is infinite.

For each block $B$ and $i\in[q]$ choose a uniform random permutation $\pi_{B,i}$ of $[q]$ subject to $\pi_{B,i}(h_B(a_B))=i$. Choose these permutations independently over blocks and inputs, conditional on the ordering marks. For $v\in B$ set
\[
 F_{B,v}(i)=\pi_{B,i}\bigl(h_B(v)\bigr).
\]
If the colour at $a_B$ is $i$, the assignment $v\mapsto F_{B,v}(i)$ properly colours the entire block. If $h_B(v)=h_B(a_B)$, then $F_{B,v}$ is the identity map on $[q]$. Otherwise $F_{B,v}(i)$ is uniform on $[q]\setminus\{i\}$, independently for distinct $i$. Call a transition of this second kind \emph{active}.

Fix $v_0$ and let $v_{j+1}=p(v_j)$, $B_j=B(v_j)$ and $F_j=F_{B_j,v_j}$. A boundary colour at $v_m$ propagates down to $v_0$ by
\[
 \Psi_m=F_0\circ F_1\circ\cdots\circ F_{m-1}.
\]
Conditional on the reference colourings the maps here are independent, since they use distinct blocks. Two distinct current inputs $i,j$ at an active transition have probability
\[
 \delta_q=\frac{q-2}{(q-1)^2}>0
\]
of getting the same output because their two allowed output sets have $q-2$ common elements. Once two colours agree they continue to agree under all subsequent maps. Consequently, processing the maps from $F_{m-1}$ down to $F_0$ and taking a union bound over pairs shows that
\[
 \PP\bigl(|\Psi_m([q])|>1\,\bigm|\,\text{ordering marks}\bigr)
 \le {q\choose 2}(1-\delta_q)^{s_m},
\]
where $s_m$ is the number of active transitions in the first $m$ blocks. The image sets $\Psi_m([q])$ are nested. If infinitely many transitions are active, their images therefore eventually become singletons almost surely. If only finitely many are active then all further maps are identities.

The composition of random maps from the far boundary is related to coupling from the past \cite{pw}. In either case $C(v_0)=\lim_{m\to\infty}\Psi_m(1)$ exists almost surely. Countability gives simultaneous existence at every vertex. These assignments satisfy $C(v)=F_{B,v}(C(a_B))$ for every $v\in B$, as follows by removing the first step of the ray when $v\ne a_B$, and from $F_{B,a_B}(i)=i$ otherwise. Thus the restriction of $C$ to $B$ is a permutation of its proper reference colouring. Every edge belongs to a block, proving the lemma.
\end{proof}

\begin{theorem}\label{blocks:thm:measure}
Let $G$ be a locally finite Borel graph whose components satisfy the assumptions of Lemma~\ref{blocks:lem:glue}. For every Borel probability measure $\mu$ on its vertex set, $G$ has a measurable proper $q$-colouring on an invariant conull Borel set.
\end{theorem}

\begin{proof}
Choose the reference colourings using a fixed Borel linear order of the vertex set. For a block $B$, delete the incidence-tree edge from $B$ to $a_B$. The component containing $B$ is finite, since the incidence tree is locally finite and one-ended. Let $d(B)$ be its number of nodes. This Borel integer is strictly increasing along every ancestral sequence of blocks.

For each integer $d$ and $r,i\in[q]$ sample an independent uniform permutation $\pi_{d,r,i}$ subject to $\pi_{d,r,i}(r)=i$. Use it for block $B$ and input $i$ with $d=d(B)$ and $r=h_B(a_B)$. Distinct blocks of a fixed ancestral sequence have distinct $d$ values. The independence needed in the proof of Lemma~\ref{blocks:lem:glue} therefore holds on each such sequence. For every fixed vertex, with probability one the limits exist everywhere on its countable component. The set of pairs of arrays and vertices satisfying this latter property is Borel, since the component relation is countable Borel. Fubini's theorem fixes an array for which this set of vertices is conull. It is invariant, and the limit colouring there is Borel and proper.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.87]
\definecolor{arcA}{HTML}{067869}
\definecolor{arcB}{HTML}{A94832}
\definecolor{arcC}{HTML}{425F9E}
\foreach \x in {-1,0,1} \draw[densely dashed,black!50] (\x,-1)--(\x,1);
\foreach \y in {-1,0,1} \draw[densely dashed,black!50] (-1,\y)--(1,\y);
\draw[line width=2.8pt,arcA] (1,0)--(1,1);
\draw[line width=2.8pt,arcB] (0,1)--(-1,1)--(-1,0);
\draw[line width=2.8pt,arcC] (-1,-1)--(0,-1)--(1,-1);
\foreach \p in {(1,0),(1,1)} \fill[arcA] \p circle(2.5pt);
\foreach \p in {(0,1),(-1,1),(-1,0)} \fill[arcB] \p circle(2.5pt);
\foreach \p in {(-1,-1),(0,-1),(1,-1)} \fill[arcC] \p circle(2.5pt);
\fill (0,0) circle(2.8pt);
\draw[->,thick] (1.6,0)--(3.5,0) node[midway,above,font=\footnotesize]{contract};
\begin{scope}[shift={(5.2,0)}]
\coordinate (A) at (90:1.22);\coordinate (B) at (210:1.22);\coordinate (C) at (-30:1.22);
\draw[semithick] (A)--(B)--(C)--cycle;
\foreach \p in {A,B,C} \draw[semithick] (0,0)--(\p);
\fill[arcA] (A) circle(3pt);\fill[arcB] (B) circle(3pt);\fill[arcC] (C) circle(3pt);\fill (0,0) circle(3pt);
\end{scope}
\end{tikzpicture}
\caption{An event forcing four colours. The five solid bonds are open. All remaining bonds incident with the nine displayed vertices are closed. Contracting the three boundary paths gives a $K_4$ with the central cluster.}
\label{fig:kfour}
\end{figure}
\subsection{Critical geometry and a lower bound}

\begin{proof}[Proof of Theorem~\ref{blocks:thm:critical}]
At $p=1/2$, all open clusters are finite almost surely, and every fixed lattice vertex is surrounded by open lattice circuits at arbitrarily large distances. The latter follows from the Russo--Seymour--Welsh bound on annular crossings, positive association and independent choices of disjoint annuli. These facts, and the resulting nesting of open clusters, are recorded in \cite[Section~4, in particular Proposition~4.6]{hst}. Countability makes the assertions simultaneous at all vertices.

The simple quotient $Q_{1/2}$ is connected, locally finite and planar. For planarity, any finite subgraph can be represented by a finite planar subgraph of the grid and contractions of connected pieces. Moreover $Q_{1/2}$ has one end because the preimage of a finite set of its vertices is finite, and the grid has exactly one infinite component after this finite set is deleted. The components after deletion in the quotient are precisely the images of the components after deletion of the preimage in the grid.

Every block of $Q_{1/2}$ is finite. To see this for a block containing a vertex $u$, take an enclosing open circuit far enough from the entire finite cluster $u$. All its vertices belong to a single finite open cluster $W$ distinct from $u$. Deleting $W$ from the quotient disconnects $u$ from everything outside the circuit that survives the deletion, since any quotient path avoiding $W$ lifts to a grid walk avoiding $W$, which cannot cross the circuit. Thus the remaining component of $u$ is finite. A 2-connected block containing $u$ is contained in that finite component together with $W$, since deletion of $W$ cannot disconnect the block. A bridge block is already finite.

Every finite block is four-colourable by the four-colour theorem \cite{4CT,rsst}. For the iid labels needed in Lemma~\ref{blocks:lem:glue}, give each finite open cluster a representative by minimizing one fresh continuous coordinate of its lattice vertices. Take the remaining fresh coordinates of that representative as the cluster label. Conditional on the percolation configuration and all first coordinates, these labels are iid on the quotient. Applying the lemma and lifting the colours back to lattice sites gives the claimed factor-of-iid four-colouring. The rule uses only the quotient, its independent marks and the equivariant choice of cluster representatives.

One can also recover a colouring from the open and closed bonds alone. Almost surely the bond configuration has trivial stabilizer in the countable lattice automorphism group. Each nonidentity automorphism moves infinitely many edges, and one can choose infinitely many disjoint pairs of an edge and its image. Agreement on all pairs has probability zero. Root the full bond configuration successively at each site and encode it by its binary edge sequence in lattice coordinates, choosing the lexicographically least sequence over the eight choices of coordinate frame. Almost surely these codes distinguish the sites, since equal codes at different sites give an automorphism preserving the configuration. The least code in each finite cluster consequently orders the clusters in an equivariant, measurable way. Choose the block reference colourings using this order and use the arrays indexed by descendant size from Theorem~\ref{blocks:thm:measure}. For each fixed bond configuration and lattice site the construction succeeds almost surely over the arrays. By Fubini we may fix one deterministic array that succeeds almost surely over bond configurations simultaneously at all sites. This is an automorphism-equivariant colouring from the bond configuration alone.

For the lower bound, let $0<p<1$ and consider the square $\{-1,0,1\}^2$. The eight boundary vertices form a cycle in the grid. In counterclockwise order starting at $(1,0)$, partition them into consecutive arcs of lengths $2,3,3$. Each arc contains a lattice neighbour of $(0,0)$. Prescribe all edges along the three arcs to be open and every other edge meeting the square to be closed. This finite event has positive probability. Its four clusters are the centre and the three arcs. The arcs touch pairwise at the three intervening closed edges of the boundary cycle, and all three touch the centre. The quotient consequently contains a $K_4$ on this event. Disjoint, well-separated translates give independent instances, so almost surely the quotient contains a $K_4$. Thus four colours are necessary. For $p>1/2$ the matching upper bound is \cite[Corollary~4.2]{hst}.
\end{proof}

\endgroup

\par\FloatBarrier\Needspace{8\baselineskip}

\section[The radius of a critical colouring]{The coding radius of a critical four-colouring}\label{sec:coding}
\begingroup

\newcommand{\Prob}{\mathbb P}

\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}

In bond percolation on $\Z^2$ retain each edge independently with probability $1/2$. Write $Q$ for the simple quotient graph on the open clusters, joining two different clusters if a lattice edge connects them. A colouring of $Q$ lifts to a function on lattice sites constant on every open cluster. We use the iid vertex and edge marks of Hsu, Sium and Thornton \cite[Definition~3.2]{hst}. Independent auxiliary uniforms can be read from coordinates of the marks separately from the percolation indicators. Write $B_r(x)=\{y:\|y-x\|_\infty\le r\}$ and give a lattice box the information in its site marks and the bonds and edge marks with both endpoints in the box. A coding radius is a radius at which these data determine the output at the centre almost surely. Our upper bound gives a finite observable certificate. Our lower bound applies even to the least radius at which the conditional output distribution is concentrated on one colour.

\begin{theorem}\label{coding:main}
There is a factor-of-iid proper four-colouring of $Q$, equivariant under every square-lattice automorphism, with
\[
               \PP(R>t)\le C t^{-c}\qquad(t\ge1)
\]
for some $C,c>0$. In particular $\chi_{\mathrm{fiid}}(Q)=4$.
\end{theorem}

This gives the critical case of the second question in \cite[Question~6.6]{hst}, where the previous upper bound was five. Holroyd, Schramm and Wilson used critical percolation to construct finitary colourings of the ordinary grid \cite{hsw}. Here the prescribed random clusters themselves must be monochromatic.

Theorem~\ref{coding:lower} gives a lower bound valid for every finite or countable palette. If $\pi_1(r)$ denotes the critical probability of an open arm from the origin to distance $r$, the four-colouring above satisfies
\[
           \pi_1(r)\ \le\ \PP(R>r)\ \le\ C r^{-c}.
\]
The square-lattice estimate $\pi_1(r)\ge c' r^{-1/6}$ implies that every coding has infinite $1/6$-moment \cite[Section~6.4, after Proposition~6.10]{dmt}. The optimal decay exponent for four colours remains undetermined.

\subsection{A positive probability of two adjacent surrounding clusters}
Write $B_r=[-r,r]^2$ and $A(a,b)=B_b\setminus B_a$. Distances in the plane are measured in the $\ell^\infty$ norm. Dual circuits below are made of dual edges crossing \emph{closed} primal bonds. A primal circuit is made of open bonds. We use the critical Russo--Seymour--Welsh estimates, which give the following bounds. For fixed aspect ratios, open crossings of rectangles and surrounding primal or dual circuits in annuli have probabilities bounded below uniformly in scale \cite[Section~4]{hst}.

\begin{lemma}\label{coding:good}
There are $r_0$ and $\eta>0$ such that at every integer scale $r\ge r_0$, an event depending only on bonds with midpoints in $A(r-2,16r+2)$ has probability at least $\eta$ and certifies all of the following.
\begin{itemize}
\item Two distinct open clusters $U,V$ contain nested primal circuits surrounding $B_{2r}$, with the circuit of $U$ inside that of $V$.
\item $U$ and $V$ are adjacent in $Q$.
\item An inner dual circuit separates both clusters from $B_r$, and an outer dual circuit separates them from the exterior of $B_{16r+1}$. In particular the two clusters can be fully explored within $B_{16r+2}$.
\end{itemize}
\end{lemma}

\begin{proof}
Require closed dual circuits in $A(r,2r)$ and $A(12r,16r)$, and primal circuits in $A(3r,4r)$ and $A(8r,10r)$, all surrounding the smaller box of their annulus. These four events concern disjoint bonds and have probabilities bounded below by positive constants. Minor rounding of dual coordinates changes none of the bounds. In the first primal annulus select the innermost surrounding circuit $\gamma$, and in the second select the outermost surrounding circuit $\Gamma$. Conditional on their identities, the bonds strictly between the two circuits are independent fair bonds. Indeed, being the innermost specified circuit can be decided using its boundary and its inside, and the outermost version by using its boundary and its outside. These are the standard extremal circuits in square annuli (see also \cite{dhs}). The two dual circuit requirements are in the already excluded inner and outer regions, so they preserve this conditional independence.

In the finite annular graph between $\gamma$ and $\Gamma$, let $E$ be the event that there is a separating closed dual circuit. Uniformly over the two boundary circuits,
\[
                  u\le \PP(E\mid\gamma,\Gamma)\le1-u
                  \tag{A}
\]
for a constant $u>0$. A dual circuit in $A(5r,6r)$ gives the first inequality. For the second, complete the independent bonds between the two circuits to an independent plane. An open left-to-right crossing of the rectangle $[0,11r]\times[-r,r]$ in this completion contains an open subpath from $\gamma$ to $\Gamma$ in the annular graph. To extract it, stop at the first intersection with $\Gamma$, then keep the segment after the last preceding visit to $\gamma$. Its start is inside $\gamma$ and its endpoint is outside $\Gamma$. RSW bounds the crossing probability below. Since the existence of the subpath uses only the annular bonds and the already open boundary circuits, (A) follows.

By the van den Berg--Kesten inequality for disjoint occurrence of increasing events in the closed-bond variables \cite{bk}, the chance of \emph{two edge-disjoint} separating closed dual circuits is at most $\PP(E\mid\gamma,\Gamma)^2$. Thus with conditional probability at least $u^2$ there is one such circuit and there are no two edge-disjoint ones.

On this event the minimum number of closed bonds on a primal path from $\gamma$ to $\Gamma$ equals one. To see the upper bound, write $d(z)$ for the minimum number of closed bonds needed to reach $z$ from $\gamma$ in the annulus. If $d(\Gamma)\ge2$, then for each of $j=1,2$ the edge boundary of $\{z:d(z)<j\}$ is a cut separating the two circuits. Every edge of this boundary is closed and joins distance $j-1$ to $j$. By annular planar duality the boundary contains a separating dual circuit (take the outer dual boundary of the set reachable from the inner circuit). The two levels give edge-disjoint dual circuits. For the reverse bound an open path would cross the single closed dual circuit. A path using exactly one closed bond shows that the two surrounding open clusters are adjacent. The intervening dual circuit shows they are distinct even in the full plane. The two outermost requirements on dual circuits give the stated confinement. This proves the lemma.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.75cm,y=.68cm,font=\small]
\foreach \r in {1.02,2.8}{\draw[rust,thick,densely dashed,rounded corners=2pt] (-\r,-\r) rectangle (\r,\r);}
\foreach \r in {1.55,2.25}{\draw[accent,line width=1.6pt,rounded corners=2pt] (-\r,-\r) rectangle (\r,\r);}
\fill (0,0) circle(1.8pt) node[below] {$o$};
\draw[accent,line width=1.7pt] (1.55,0)--(1.78,0);\draw[black,densely dotted,line width=1.2pt] (1.78,0)--(2.02,0);\draw[accent,line width=1.7pt] (2.02,0)--(2.25,0);
\node[anchor=west] at (3.65,1.7) {Disjoint closed dual circuits};
\draw[rust,dashed] (2.8,1.7)--(3.5,1.7);
\node[anchor=west] at (3.65,.55) {Two open primal circuits};
\draw[accent] (2.25,.55)--(3.5,.55);
\node[anchor=west,align=left] at (3.65,-1.0) {One closed bond on a path\\joining their clusters};
\draw[black!60] (1.9,-.12)--(2.9,-1)--(3.5,-1);
\end{tikzpicture}
\caption{A successful annulus. The two open circuits lie in distinct adjacent clusters. Their colours must differ in every reference colouring. Passing this block gives a chance to erase the choice of the distant boundary colour. The dual circuits keep both clusters inside a finite observation window. Shapes and distances are schematic.}
\label{fig:coding}
\end{figure}

\subsection{Random colour transfers}
Almost surely the critical open clusters are finite, and arbitrarily large enclosing open circuits exist about every site \cite[Section~4]{hst}. The graph $Q$ is one-ended, since removing finitely many of its vertices amounts to removing a finite union of finite clusters in the one-ended lattice. It is locally finite and its finite subgraphs are planar minors of finite lattice subgraphs.

Every block of $Q$ is finite. For a block containing $v$, take an open circuit surrounding the whole cluster $v$ whose own cluster $W$ is distinct from $v$. Such circuits exist outside every fixed box since every cluster is finite. Every path escaping the circuit intersects $W$, so the component of $v$ in $Q-W$ is finite. Any 2-connected block containing $v$ lies in this component together with $W$. A bridge, regarded as a block on two vertices, already has finite size.

Let $T$ have one node for every block and every quotient vertex, with edges for membership. This is a locally finite one-ended tree. Indeed it is the block--cutpoint tree with the noncut vertices restored as leaves. Two infinite branches separated by one node would give two infinite parts of $Q$ separated by a finite vertex set. For each vertex $v$ let $D(v)$ be its next block toward the end, and $p(v)$ the following vertex. For any block $D$ let $a_D$ be its incident vertex toward the end.

Give each cluster its own ordering key by taking the minimum of a fresh continuous vertex mark over its lattice sites. In each block $D$ let $h_D$ be its lexicographically first proper four-colouring in this order, which exists by the four-colour theorem. Give each block an independent stream of additional randomness as follows. Every lattice bond between distinct clusters belongs to the unique block of its quotient edge. Take among all such lattice bonds of a given finite block the one with the least fresh independent ordering mark, and use further independent coordinates of that bond for the block. Conditional on the bonds and ordering marks these streams are independent, since distinct blocks choose different bonds.

For each block $D$ and input $i\in[4]$, sample a uniform permutation $\pi_{D,i}$ that sends the reference colour of $a_D$ to $i$. Make all these choices independently. The input $i$ then gives the proper colouring $\pi_{D,i}\circ h_D$ of $D$. Its output at $v\in D$ is
\[
            F_{D,v}(i)=\pi_{D,i}(h_D(v)).
\]
If $h_D(v)=h_D(a_D)$, this map is the identity. Otherwise call the transition \emph{active}. For distinct inputs at an active transition the outputs are independent uniforms on the respective three-element allowed sets. The sets overlap in two colours, so the probability of agreement is $2/9$.

Starting at $v=v_0$, put $v_{j+1}=p(v_j)$ and $F_j=F_{D(v_j),v_j}$. The map from a colour at $v_m$ down to a colour at $v_0$ is $\Psi_m=F_0\circ\cdots\circ F_{m-1}$. Conditional on all bonds and ordering keys, its factors are independent across the distinct blocks on the path. If there are $s$ active steps, then
\[
 \PP\!\left(\left|\Psi_m([4])\right|>1\,\middle|\,\text{bonds and keys}\right)
                  \le 6(7/9)^s.                         \tag{B}
\]
Indeed, run any pair of colours down from the far boundary. It has probability $2/9$ to merge at each active step while it is still distinct. Merged colours stay together. Take the union bound over the six pairs. The image sets $\Psi_m([4])$ decrease with $m$.

\subsection{Finite certificates and the tail}
Take radii $r_j=r_0 32^j$, $j=1,2,\ldots$, centred for now at a fixed lattice site $o$. The events of Lemma~\ref{coding:good} for these annuli use disjoint bond sets. With probability at least $1-\exp(-c_1 N)$, at least $\eta N/2$ of the first $N$ scales succeed, by a standard Chernoff bound.

At a successful scale both surrounding clusters $U,V$ occur, in this order, as vertex nodes of the path in $T$ from the cluster of $o$ to the end. Indeed $U$ separates $o$ from $V$ and from infinity, and $V$ separates $U$ from infinity. These statements follow by lifting quotient paths to lattice walks and using the two disjoint nested primal circuits. The inner dual circuit excludes the possibility that $o$ belongs to either cluster. Since $U$ and $V$ are adjacent, their path in $T$ consists of the two vertices and their single common block. Its reference colouring assigns different colours to them. Thus this scale forces an active transition. The two confining dual circuits and the spacing of the scales ensure that different successes give distinct ordered pairs in order along the ray, hence distinct active blocks.

Almost surely there are infinitely many successes. Equation (B) and nesting imply that $\Psi_m([4])$ is eventually a singleton at the cluster of $o$. This occurs at every lattice site simultaneously. Define the colour to be that eventual value. Removing the first factor of a composite shows that the colours obey $C(v)=F_{D,v}(C(a_D))$ on each block. Every edge is therefore properly coloured. The definition uses the oriented block tree and iid marks. The origin and the annuli serve only to prove stabilization. The resulting map is equivariant under the full automorphism group of the grid.

For an explicit finite certificate, let $V$ be the outer surrounding cluster of the last successful scale among the first $N$. Read all the bonds and marks of $B(o,16r_N+2)$. The outer primal circuit in $V$ separates $o$ from infinity. The enclosing closed dual circuit certifies the entire finite cluster $V$ within this box. Every cluster on the $o$ side of $V$ is confined within its enclosing primal circuit unless it is $V$ itself. Thus the box determines the component $K$ of the cluster of $o$ in $Q-V$ and the entire induced graph on $K\cup\{V\}$. Any path from $K$ into the unexplored part passes through $V$. The blocks on the incidence-tree path from the cluster of $o$ to $V$ are their full blocks in $Q$ (a larger block crossing $V$ would be disconnected by deletion of $V$). Their directions toward the end point toward $V$. Their full cluster lists and chosen randomness bonds are known, so the box determines the composite from $V$ to $o$.

If this composite has singleton image, the colour of $o$ is determined whatever the exterior configuration in the conull domain of the factor. Conditional on the bonds and keys, on the event of at least $\eta N/2$ successes, the probability of failure is at most $6(7/9)^{\eta N/2}$ by (B). Hence
\[
              \PP(R>16r_N+2)\le e^{-c_1 N}+6(7/9)^{\eta N/2}.
\]
Since the scales are geometric, this implies the asserted power-law upper bound.

The local witness in Figure~\ref{fig:kfour} proves that four colours are necessary.

\subsection{The cluster-radius lower bound}
We now allow any bond probability $0<p<1$. Only translation equivariance is needed here. Write $C(x)$ for the open cluster of site $x$, and let $c(x)$ denote its colour.

Let $\mathcal F_r(x)$ be the box information specified above. We use the smallest almost-surely determining radius
\[
 R(x)=\inf\left\{r\ge0:\ \Prob\big(c(x)=a\,\big|\,\mathcal F_r(x)\big)=1
                     \text{ for some colour }a\right\},
\]
over integer radii, with $\inf\varnothing=\infty$. This definition ignores changes to the factor on null sets. A usual determining coding radius is at least $R(x)$. Counting the bonds incident to $B_r(x)$ instead changes radius comparisons by at most one.

\begin{theorem}\label{coding:lower}
For $0<p<1$, every factor proper cluster colouring with a finite or countably infinite palette satisfies, simultaneously for all $x$ almost surely,
\[
 R(x)\ \ge\ 1+\sup_{y\in C(x)}\|x-y\|_\infty .
\]
There exists a countable-palette proper colouring attaining equality simultaneously at all sites.
\end{theorem}

\begin{proof}[Lower bound]
Fix an integer $r\ge0$. The event $A_r$ that the origin connects by an open path inside $B_r(0)$ to its inner vertex boundary is precisely the event that the cluster radius is at least $r$. In particular $A_0$ is certain. Suppose $\Prob(A_r,\ R(0)\le r)>0$. If a colour is determined at a smaller radius, then it is still determined at radius $r$ almost surely, by the tower property. There are countably many colours and finitely many possible bond configurations in the box. Fix a colour $a$ and an internal bond configuration $\xi$ such that the $\mathcal F_r(0)$-event
\[
  H=\big\{\omega|_{E(B_r(0))}=\xi,\ 
            \Prob(c(0)=a\mid\mathcal F_r(0))=1\big\}
\]
has positive probability and $\xi$ contains a path to the boundary. Choose a boundary vertex $u$ reached by this path and one face of the box containing $u$. For the geometric description, call the outward normal direction up and a parallel direction right.

Place a second copy of the box far to the right of the first. The events $H$ in the first box and its translate in the second are independent, and so their intersection has positive probability. On this intersection both roots have colour $a$ almost surely, by equivariance. Now prescribe finitely many bonds outside the two observed sets to make these roots belong to distinct adjacent clusters. From $u$ and from its translate take two open steps up. In the row two steps above both boxes, connect the resulting points by a horizontal path, opening all bonds along it except for one middle bond. Close all other bonds leaving the two boxes and all other previously unspecified bonds incident to the added paths. Each root connects to its own endpoint of the closed middle bond and neither cluster has any other exit. The clusters are distinct and adjacent. These exterior requirements are independent of the two local events and have positive probability for $0<p<1$. They contradict properness. Taking all radii and sites proves the inequality, including the assertion on infinite clusters.
\end{proof}

\begin{proof}[Attainment]
Give every site an auxiliary independent infinite sequence of fair bits. Almost surely all site sequences are distinct. For a finite cluster $C$ let $\partial^+C$ consist of all sites outside $C$ adjacent to it. Choose the least positive integer $m$ at which no sequence on $C$ has the same length-$m$ prefix as a sequence on $\partial^+C$. Both sets of sites are finite, so $m$ exists. Colour $C$ by $(m,S)$, where $S$ is the set of length-$m$ prefixes on $C$. This palette is countable. If adjacent finite clusters $C,D$ shared the same $(m,S)$, the prefix of any site of $D$ adjacent to $C$ would lie both in $S$ (by $D$'s colour) and outside $S$ (by $C$'s choice of $m$). If an infinite cluster exists, assign it one special colour. Almost surely there is at most one infinite cluster~\cite{burton}.

At a site of a finite cluster the internal bonds of the box of radius $1+\sup_{y\in C(x)}\|y-x\|_\infty$ show the entire cluster, including the closed status of every bond leaving it. The site marks in that box also show its colour. Thus this radius determines the output. The lower bound gives equality, including on the infinite cluster.
\end{proof}

\begin{corollary}
Writing $\pi_1^p(r)=\Prob_p(0\longleftrightarrow\partial B_r(0))$, every countable-palette coding satisfies
\[
 \Prob_p(R(0)>r)\ge \pi_1^p(r).
\]
Equality holds for the factor of Theorem~\ref{coding:lower}. In particular the following conclusions apply to every finite palette as well.
\begin{enumerate}
\item For $0<p<1$, $\Prob_p(R(0)>r)\ge p^r$, as witnessed by a straight open path.
\item At $p=1/2$, $\Prob(R(0)>r)\ge c r^{-1/6}$ and $\E[R(0)^{1/6}]=\infty$.
\item For $1/2<p<1$ the coding radius is infinite at every site of the infinite cluster. In particular no such colouring is a finitary factor.
\end{enumerate}
\end{corollary}

The critical estimate is the square-lattice Bernoulli one-arm lower bound stated by Duminil-Copin, Manolescu and Tassion~\cite[Section~6.4, following Proposition~6.10]{dmt}. The moment assertion follows by integrating the tail. A shorter route to the weaker exponent $1/2$ uses the positive critical crossing probability of a square. Any left-to-right crossing has a vertex on the middle vertical line with two edge-disjoint arms to distance at least $r$ in the maximum norm, where $2r$ is the side length. The BK inequality and a union bound along that line give $c\le (2r+1)(\pi_1^{1/2}(r))^2$. The supercritical assertion uses the Harris--Kesten critical value~\cite{hk}. Hsu, Sium and Thornton~\cite{hst} obtain a factor four-colouring above this value. Theorem~\ref{coding:lower} locates a positive-density set where every such four-colouring necessarily requires unbounded inspection.

\endgroup

\par\FloatBarrier\Needspace{8\baselineskip}

\subsection{What a finite observation can tell a four-colouring}
Fix $0<p<1$ and allow independent auxiliary lattice marks. Given the internal bonds and marks of a finite square $B$, call a vertex $u\in B$ exposed if it has an open path inside $B$ to its inner boundary. For a translation-equivariant proper four-colouring, the conditional law of $c(u)$ given these observations has all four colours in its support, almost surely on exposure.

Indeed, otherwise a positive-probability local event restricts the support to a fixed set of at most three colours. Restrict to one internal bond configuration and one exposed boundary port. Plant four translated copies of this event in disjoint boxes. Outside the boxes, finitely many bonds can be prescribed so their four exposed clusters are pairwise adjacent. Here are details of the planar routing. Draw a plane $K_4$ with four large disjoint vertex disks and six disjoint narrow edge strips meeting only the corresponding disks. Put one observation box strictly inside each vertex disk. From its designated port, run a short outward stem to a tree in the annulus between box and disk connecting the three incident strip entrances. Such a tree can follow an arc around the box. Use open paths in each strip except for one closed middle bond, and close all unprescribed outgoing bonds of the boxes and of the new trees and paths. All features external to the fixed boxes can be spaced arbitrarily widely and routed along square-grid paths by using disjoint open corridors for disjoint arcs, joining the finitely many branches inside small neighbourhoods of their endpoints. This gives a finite bond prescription, independently of the four observed windows, and creates exactly the desired six adjacencies. The four roots, still restricted almost surely to the three fixed colours, would form a $K_4$. This is impossible.

Consequently, if a box determines the colour of a site, it also contains the entire open cluster of every neighbour of its cluster, strictly away from the box boundary. The lower bound of \S\ref{sec:coding} first exposes the site's own cluster completely. Every neighbouring cluster then has a contact site inside the observed box. If any such cluster reached the boundary, the contact site's conditional support would include the colour already fixed at the root, contrary to properness. The assertion follows by taking the finite union over potential contact sites and then all boxes. In particular the coding radius of a four-colouring is infinite also on every finite cluster adjacent to a supercritical infinite cluster. This reasoning uses a palette of exactly four.

\par\FloatBarrier\Needspace{8\baselineskip}

\section[Exponential coding at small density]{Four colours with exponential coding tails at small bond density}\label{sec:sparse}
\begingroup

\newcommand{\Z}{\mathbb Z}

\newcommand{\Prob}{\mathbb P}

\newcommand{\fiid}{\mathrm{fiid}}

Let $Q_p$ be the simple graph obtained by contracting each open cluster of independent bond percolation of parameter $p$ on $\Z^2$. A factor-of-i.i.d. colouring is an automorphism-equivariant measurable colouring from the underlying independent lattice labels, with fresh independent marks available. The colouring is constant on each open cluster and distinguishes any two adjacent clusters. These are the conventions of Hsu, Sium and Thornton \cite[Definitions 3.1--3.2]{hst}.

\begin{theorem}\label{sparse:main}
Let $p_{\mathrm{nn}}=1/\rho(M)$ for the nonnegative integer matrix $M$ in \eqref{sparse:matrix}. Then $\chi_{\fiid}(Q_p)=4$ for $0<p<p_{\mathrm{nn}}$. In particular this holds for $0<p\le 1/15$.
\end{theorem}

Hsu, Sium and Thornton prove an upper bound of five when $p\le 1/2$ and ask whether four suffice \cite[Question 6.6]{hst}. Section~\ref{sec:blocks} treats $p=1/2$ by colouring finite blocks. Theorem~\ref{sparse:main} gives a positive subcritical interval by a different argument. At $p=0$ the problem reduces to the ordinary grid, for which a factor-of-i.i.d. three-colouring is known \cite{hsw}.

\subsection{Extending colours through singleton clusters}

Call a lattice site \emph{clean} if all four incident bonds are closed. Such a site is a singleton cluster. Let $U$ consist of the clean sites whose nearest-neighbour component in the clean sites contains a cycle. The induced graph on $U$ is the same in the grid and in $Q_p$.

\begin{lemma}\label{sparse:extend}
Suppose the bond law is stationary, its open clusters are finite almost surely, and almost surely every site is surrounded by a nearest-neighbour circuit of clean sites. Then $Q$ has a factor four-colouring from the bonds and independent marks, equivariant under the symmetries of the lattice.
\end{lemma}

\begin{proof}
Every clean circuit lies in $U$. Every component of $Q-U$ is finite. Indeed, start with a site in a cluster outside $U$ and take a clean circuit around it. A path in $Q$ avoiding $U$ lifts to a grid walk avoiding the circuit, by connecting entry and exit sites within each visited open cluster. Thus it stays inside the circuit. Each finite component of $Q-U$ is planar and can be four-coloured. To choose the colouring measurably, use independent continuous marks to order the clusters (for instance, use the least mark in each finite cluster) and choose the lexicographically first valid colouring.

It remains to extend this precolouring to $U$. Each vertex in $U$ has degree at most four in $Q$, and every component of $U$ contains an induced even cycle. Indeed, the sites form a bipartite grid subgraph and a shortest cycle has no chord. In each component choose a disjoint family of shortest cycles, maximal among such families. This choice can be made equivariantly using marks. For each fixed length the intersection graph of candidate cycles has finite degrees and is measurably countably colourable. To see this directly, encode each cycle by the finite sorted sequence of distinct vertex marks and convert the sequence injectively to a binary real. Use the shortest finite prefix of this code distinguishing it from the codes of all its neighbours. Enumerate the finite prefixes and process the corresponding independent classes in order, accepting a cycle when it meets no earlier accepted cycle. Component girth is measurable, so the construction can be applied separately at each girth. At least one accepted cycle lies in each component.

Give every site in $U$ to a nearest accepted cycle in the intrinsic graph distance on $U$, breaking ties using the cycle codes. These cells contain their defining cycles, and shortest paths to the chosen cycle stay within the cell. Every cell is finite almost surely. Have each site send one unit of mass to the least-marked vertex of its chosen cycle. Stationarity gives expected incoming mass at the origin at most one, by the mass-transport principle. Countability rules out an infinite cell anywhere almost surely.

The adjacency graph of the finite cells is locally finite. Countably colour this graph by the same finite-prefix rule applied to the codes of the defining cycles. Process one independent class of cells at a time. In a cell, colour all vertices off its defining cycle in decreasing order of their intrinsic distance to the cycle, breaking ties by their marks. Each vertex has an uncoloured neighbour closer to the cycle, so at most three colours are forbidden when it is processed. On the cycle itself, each vertex still has a list of at least two available colours. To see that an even cycle is 2-list-colourable, reduce the lists to size two. Alternate when the lists are identical. Otherwise choose a colour at one end of an edge which is absent from the list at the other end, then proceed greedily around the cycle, ending at the latter vertex. As the cycle is induced, this completes the colouring. This is the even-cycle case of the classical degree-list argument \cite{ert}. All choices use the configuration and the marks by measurable rules.
\end{proof}

\subsection{When do clean circuits surround all sites?}

Call the sites incident with at least one open bond \emph{dirty}, and give them star adjacency (maximum-coordinate distance one). Define an auxiliary graph $D$ on all lattice bonds by joining distinct bonds when some pair of their endpoints are at maximum-coordinate distance at most one. An open-bond component of $D$ means a component of its subgraph induced by the open bonds. The open bonds form independent site percolation on $D$.

\begin{lemma}\label{sparse:rings}
If the probability that the open component of a fixed bond in $D$ reaches graph distance $n$ decays exponentially in $n$, almost surely every lattice site is surrounded by clean circuits.
\end{lemma}

\begin{proof}
A star path of dirty sites gives a walk of open bonds in $D$ by choosing an incident open bond at every site. A $D$-step moves a bond midpoint by at most two in maximum-coordinate distance. Consequently, a star crossing of dirty sites across the short direction of a rectangle of dimensions comparable to $n$ has probability at most $C n^2 e^{-c n}$, by a union bound over possible first bonds. Constants may change from line to line.

We use the standard site-crossing alternative on the square lattice, according to which a rectangle with no left-to-right nearest-neighbour crossing of clean sites has a top-to-bottom star crossing of dirty sites. One way to see the alternative is to follow the outer interface of the clean sites reachable from the left boundary, after attaching a full column of clean sites just to its left. On the unreached side the successive blocking sites are dirty and successive sites touch by a side or corner. The corresponding alternative holds after interchanging the axes.

For the square $[-n,n]^2$, take as the top strip $[-2n,2n]\times[n,2n]$, and use its three rotations as the other strips. Except on an event of probability at most $C' n^2 e^{-c'n}$, each strip has a long-direction clean crossing. Crossings in consecutive strips meet in their common corner square, so together they contain a clean circuit surrounding the origin. Apply Borel--Cantelli along $n=2^j$, then translate and use countability. The same argument gives circuits surrounding any prescribed finite box.
\end{proof}

For a quick numerical range, $D$ is 30-regular. For a horizontal bond the union of the radius-one squares about its endpoints has $4\times3$ vertices, incident with $31$ bonds including the original one. Counting nonbacktracking walks immediately gives the hypothesis of Lemma~\ref{sparse:rings} for $p<1/29$.

A stronger finite count gives Theorem~\ref{sparse:main}. A shortest path in the open subgraph of $D$ has no chord between its vertices, since all of them are open. In particular consecutive triples of bonds $(e,f,g)$ along the path satisfy
\[
              g\in N_D(f)\setminus(N_D(e)\cup\{e\}).
\]
Classify the ordered step $(e,f)$ by whether the bonds are parallel ($P$) or perpendicular ($C$), and by the absolute displacements of their midpoints \emph{in doubled coordinates}, respectively along and perpendicular to $e$. In the following table $C13$, for example, means a perpendicular step with displacements $1$ along and $3$ across. The last five entries in each row count the possible next steps of each type.
\begin{equation}\label{sparse:matrix}
\begin{array}{c|l|rrrrr}
 &\text{step types}& A&B&C&D&E\\\hline
 A&C11,\ P20&0&1&2&4&0\\
 B&C13,\ P40&3&3&4&4&0\\
 C&C31,\ P22&0&3&4&6&1\\
 D&C33,\ P42&3&4&5&6&1\\
 E&P02&0&2&2&4&1
\end{array}
\qquad M=\text{the displayed }5\times5\text{ matrix}.
\end{equation}
The entries can be checked by drawing the two bonds. For a reproducible enumeration, hold $e=[(0,0),(1,0)]$ fixed. For each $f\in N_D(e)$, list all horizontal and vertical bonds incident with one of the sites at maximum-coordinate distance at most one from an endpoint of $f$. Remove $f,e$ and all neighbours of $e$. Classify each remaining $g$ by its step from $f$, using $f$'s own direction. This yields the row associated with $(e,f)$. For example $f=[(1,0),(1,1)]$ has type $C11$, leaving seven next steps, of types $B,C,C,D,D,D,D$.

\begin{proof}[Proof of Theorem~\ref{sparse:main}]
The number of possible induced paths of length $n$ from one bond is bounded by the number of walks allowed by this table. Indeed the table discards only immediate backtracking and two-step chords. Every actual induced path of length $n$ uses $n+1$ distinct bonds and has probability $p^{n+1}$ of being open. Matrix multiplication and a union bound thus give exponential decay whenever $p\rho(M)<1$. For a rational certificate, $w=(5,8,9,11,6)^{\mathsf T}$ satisfies
\[
 Mw=(70,119,132,164,84)^{\mathsf T}<15w .
\]
In particular $p=1/15$ is included. The characteristic polynomial of $M$ is $t^5-14t^4-12t^3+15t^2-14t+6$. The reciprocal of its largest positive root is $0.06780166\ldots$.

Lemmas~\ref{sparse:rings} and \ref{sparse:extend} yield the upper bound. Finiteness of ordinary open clusters follows from the same exponential estimate in $D$. For the lower bound, look at the eight-site rim of a $3\times3$ square. In counterclockwise order starting at the midpoint of its right side, divide the rim into consecutive arcs of lengths $2,3,3$. Open just the five bonds along the arcs and close every other bond incident with the nine sites. The centre and the three arcs become pairwise adjacent distinct clusters. This positive-probability pattern occurs almost surely somewhere by independence on separated translates, giving a $K_4$.
\end{proof}

\subsection{An exponential coding tail in the nearest-neighbour range}
\begin{proposition}
For $0<p<p_{\mathrm{nn}}$, with $p_{\mathrm{nn}}$ defined by the matrix above, the four-colouring can be made finitary with $\Pr(R>t)\le C_p e^{-c_p t}$. Together with the lower bound in \S\ref{sec:coding}, this gives matching exponential order.
\end{proposition}
\begin{proof}
We use anchor cycles of length four. A clean unit square has four clean corner sites. For an integer $L$, let $U_L$ consist of the clean sites within clean-graph distance $L$ of some clean unit square. Membership is determined in a fixed-radius lattice box.

First choose $L$ so that components of the grid outside $U_L$ have exponentially decaying lattice diameters. The dirty star-path estimate from the matrix implies that failure of a clean long-direction crossing of a fixed-aspect rectangle of shortest side $n$ costs $O(ne^{-cn})$. In particular there is a unique infinite clean component. For detail, at all sufficiently large dyadic scales there are clean circuits around the origin in $B_{2n}\setminus B_n$ and clean left--right crossings of $[0,6n]\times[-\lfloor n/4\rfloor,\lfloor n/4\rfloor]$, by summability. Each crossing joins the circuits for $n$ and $2n$, so an unbounded component exists. Any unbounded clean path from any fixed site eventually intersects these circuits. Thus it belongs to this component. Stationarity gives positive probability that the origin belongs to it. Harris's inequality in the closed bonds shows there is positive probability that the unit square at the origin is also clean. By ergodicity a large box contains a clean unit square in the infinite clean component with probability tending to one.

Centre trial boxes at $n\mathbb Z^2$. With probability tending to one, $B_n$ contains such a square and $B_{3n}\setminus B_{2n}$ contains a surrounding clean circuit. An infinite clean path from the square must hit the circuit. After erasing loops, all vertices of that circuit can reach a clean square by clean paths in $B_{4n}$ of length at most $L=(8n+1)^2$. The event that such a square, circuit and joining path exist in $B_{4n}$ is a finite test. It suffices to enclose the central tile of side $n$ by $U_L$. Good tiles defined by this test have bounded dependence in tile units. A long path outside $U_L$ visits a long connected chain of bad tiles, since any good tile it visits traps the path within $B_{4n}$ of that tile, which is impossible for diameter greater than $8n+2$. Taking a simple star path of tile indices and using a separated positive fraction of its indices gives exponential decay when the bad probability is small. Fix such an $n$ and hence $L$. The same bound applies to lifted components of $Q_p-U_L$, since a nontrivial open cluster consists entirely of dirty sites.

Select a maximal vertex-disjoint family of clean unit squares by greedy order of iid continuous face priorities. A decision can depend only on a decreasing path in the bounded-degree intersection graph of unit squares. The probability of one of length $k$ from a given square is at most $\Delta^k/(k+1)!$. Independent face marks may be obtained from site marks. Give each plaquette to its least-marked corner, order the finitely many owned plaquettes by their corner-mark lists, and use fresh coordinates. Every clean square meets a selected square. Thus every $U_L$ site has intrinsic distance at most $L+2$ to a selected square, using a path entirely in $U_L$. Assign nearest-square cells as above. Their radii and the degrees of the cell adjacency graph are uniformly bounded, depending only on $L$.

Independently four-colour the finite complementary components. Give the cells fresh independent continuous priorities and process them in increasing order, using the same reverse-distance and even-cycle extension as in Lemma~\ref{sparse:extend}. Decreasing priority chains have the same factorial bound with the new degree constant. To certify a root colour in $B_r$, it suffices that its cell dependency chains stay in $B_{r/3}$, that determining the cells and their squares there needs no decreasing square chain leaving $B_{2r/3}$, and that the complementary components touching the required cells stay within $B_r$ with one extra layer of bonds exposed. The same complementary test suffices if the root is outside $U_L$. The membership test has fixed radius, and cell steps have bounded diameter. A union bound over $O(r^2)$ possible start sites in these boxes, the exponential complementary tail and the two factorial chain bounds give $Ce^{-cr}$ after modifying constants. These finite certificates also verify that the resulting factor is finitary.
\end{proof}

\endgroup

\par\FloatBarrier\Needspace{8\baselineskip}

\section[Four colours from diagonal circuits]{A larger four-colour interval from diagonal circuits}\label{sec:diagonal}
\begingroup

\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}

Following the factor model of Hsu, Sium and Thornton \cite[Definitions~3.1--3.2]{hst}, let $Q_p$ be the simple graph obtained by contracting each open cluster in independent bond percolation on $\Z^2$. An equivariant colouring may use the independent lattice labels generating the bonds and additional independent uniform marks at the sites. All assertions hold almost surely.
\begin{theorem}\label{diagonal:main}
For $0<p\le1-s_c^{1/4}$, the factor-of-iid chromatic number of $Q_p$ equals four.
\end{theorem}
This gives a subcritical interval in Question~6.6 of Hsu, Sium and Thornton \cite{hst}, who give a five-colour upper bound in this range. Wierman and Oberly's bound $s_c\le 0.666894$ \cite{WO} gives the unconditional inclusion $0<p\le0.0963231$ for the improved construction. Jacobsen's numerical estimate $s_c\approx0.59274605079210$ \cite{jacobsen} places the basic endpoint near $0.1225605$ and the improved endpoint with five-site crosses near $0.1225649$. The numerical substitution differs from the rigorous bound obtained using Wierman and Oberly.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.57cm,y=.57cm,font=\small]
\begin{scope}
\draw[step=1,black!24,thin] (-3,-3) grid (3,3);
\fill[accent!8] (0,2)--(2,0)--(0,-2)--(-2,0)--cycle;
\draw[accent,line width=1.45pt] (0,2)--(2,0)--(0,-2)--(-2,0)--cycle;
\foreach \a/\b in {0/2,1/1,2/0,1/-1,0/-2,-1/-1,-2/0,-1/1}{\filldraw[draw=accent,fill=white,line width=.85pt] (\a,\b) circle(3pt);}
\node[below,align=center] at (0,-3.22) {A diagonal circuit};
\end{scope}
\begin{scope}[shift={(9.6,0)}]
\draw[step=1,black!24,thin] (-2.25,-2.25) grid (2.25,2.25);
\foreach \x/\y in {1/0,-1/0,0/1,0/-1}{\draw[rust,line width=2.1pt] (0,0)--(\x,\y);\filldraw[fill=white,draw=accent,line width=.9pt] (\x,\y) circle(3pt);}
\fill[rust] (0,0) circle(3pt);
\node[below,align=center] at (0,-3.22) {An isolated five-site cluster};
\end{scope}
\end{tikzpicture}
\caption{Left, consecutive sites on the circuit are opposite corners of plaquettes. All the marked sites can receive one colour since no grid edge joins two of them. Right, the four potential sites are leaves of a single open cross. Its centre has no neighbour outside that cluster. The heavy bonds on the right are open. The diagonal segments on the left are added edges.}
\label{fig:diagonal}
\end{figure}

\subsection{Disjoint separating circuits}
Call a site clean when its four incident bonds are closed. On a fixed parity class the incident bond sets are disjoint, so the clean indicators are independent with parameter $(1-p)^4$. Thin the clean sites independently with retention $s_c/(1-p)^4$, calling the resulting sites active. On either parity separately, with the four diagonal steps $(\pm1,\pm1)$ as edges, this is critical square site percolation. We use two classical critical percolation facts from \cite{Russo,Grimmett}. There is no infinite active component, and the probability of an active circuit around the centre of a fixed-shape square annulus is bounded below uniformly in its scale. Independence between the two parity classes is unnecessary.

We use the lattice $\ell^1$ norm and write $B(z,r)$ for a lattice ball. Its intersection with the parity of its centre is a square in the diagonal lattice. Choose even integers $R_n$ recursively with $R_1\ge100$ and $R_m>100 R_{m-1}$, sufficiently large that
\[
 \PP\left(\begin{array}{c}
 \text{an active diagonal path of either parity goes from}\\
 B(0,3R_{m-1}+3)\text{ to the complement of }B(0,R_m/4)
 \end{array}\right)\le2^{-m}\quad(m\ge2).
\]
This is possible by absence of infinite active clusters and finiteness of the inner ball. The sequence is deterministic and does not select a lattice origin.

Using fresh independent marks take Bernoulli seeds of density $R_n^{-2}$ at scale $n$, independently across sites and scales. A seed $z$ is isolated when no other seed of that scale lies within distance $6R_n$. From every isolated seed use its own parity and search for a simple active diagonal circuit in the annulus $R_n\le\|u-z\|_1\le2R_n$ surrounding the inner ball (equivalently take the usual circuit around the centre in the annulus). To choose one when it exists, order undirected edges by their pairs of endpoint marks, and use the lexicographically first sorted edge list of any eligible simple circuit. All marks for tie-breaking are independent and continuous. Call this the candidate. Distinct candidates at the same scale lie in disjoint annuli. Discard a candidate if one of its vertices has lattice distance at most two from a vertex of any candidate of strictly larger scale. All surviving curves are disjoint as plane curves. In particular two opposite diagonals of a plaquette cannot be used by different survivors, and a single candidate is a simple curve in one diagonal lattice.

Fix the origin. At scale $n$ the event of exactly one seed in $B(0,R_n/8)$ and no other seed in $B(0,7R_n)$ has probability bounded below by an absolute positive constant. That seed is isolated. Conditional on its location, the probability of a candidate is bounded below by the annular circuit bound. The event that both occur depends on the percolation and thinning marks only in the annulus with radii $7R_n/8-2$ and $17R_n/8+2$ about the origin, together with the scale-$n$ seed marks. (Existence does not depend on the tie-breaking marks.) These events are independent across scales and occur infinitely often almost surely. All resulting candidates lie in $B(0,3R_n)$ and surround $B(0,R_n/2)$.

If a candidate at a larger scale $m>n$ comes within two of this candidate, it has a vertex in $B(0,3R_{m-1}+2)$ and also a vertex outside $B(0,R_m/4)$. Indeed, it surrounds a ball of radius $R_m$ and thus has diameter at least $R_m$. Its active path witnesses the event bounded by $2^{-m}$. By Borel--Cantelli these events occur at only finitely many $m$. All sufficiently large origin-surrounding candidates just found therefore survive. Translation and countability give simultaneous enclosure of every finite box by arbitrarily distant surviving circuits.

\subsection{From circuits to a factor colouring}
Add the diagonal segments of every surviving circuit to the plane grid and then contract each circuit to one vertex, in addition to contracting each original open cluster. Denote the resulting simple graph by $H$. Each circuit consists of distinct clean singleton clusters, all on the same parity. Hence no original edge of $Q_p$ has its endpoints identified by a circuit contraction. A proper colouring of $H$ therefore pulls back to one of $Q_p$. The augmented grid is planar, so every finite subgraph of $H$ is planar because its edges can be realized in a finite planar subgraph using finite connected branch sets. All branch sets are finite, because the original open clusters are subcritical (already $s_c\ge1/3$ by the path-counting lower bound). Thus $H$ is locally finite. The augmented grid has one end since it contains the original grid and only finitely many vertices are deleted in a test for ends. Contracting finite connected branch sets preserves one-endedness here because every infinite component after deletion of finitely many branch sets intersects the unique infinite grid component surviving their finite preimage.

Fix any vertex $u$ of $H$. Take a surviving circuit enclosing its whole preimage in the bounded region, and let $v$ be the vertex representing that circuit. The component of $u$ in $H-v$ is finite. Any path in this component lifts to a walk in the augmented grid avoiding the circuit. Planarity and separation keep it inside the polygon. Every 2-connected block containing $u$ is contained in that component together with $v$, since deletion of $v$ cannot disconnect the block. Thus all blocks of $H$ are finite. By the four-colour theorem of Appel and Haken \cite{4CT}, each admits a four-colouring. Lemma~\ref{blocks:lem:glue} gives the required equivariant four-colouring.

Give each branch set of $H$ independent marks by selecting its least vertex in a fresh iid order and using further independent mark coordinates of that vertex. Conditionally on the geometry and selection marks these are iid. The lemma then applies to $H$. Every part of the construction uses lattice distances, the parity class of its own seed, and equivariantly ordered fresh marks. Thus the factor has full lattice symmetry.

The four-cluster event in Figure~\ref{fig:kfour} gives the lower bound.

\subsection{A strict enlargement using five-site clusters}
\begin{theorem}
The conclusion of Theorem~\ref{diagonal:main} holds whenever $0<p<1/2$ and
\[
 (1-p)^4+\tfrac14[p(1-p)^3]^4\ \ge\ s_c.
\]
This enlarges the parameter interval strictly.
\end{theorem}
\begin{proof}
On one parity diagonal lattice consider any tiling by aligned $2\times2$ blocks of sites. There are four offsets, or eight layouts counting both parities. The four sites of a block are the four lattice neighbours of a site $o$ of the opposite parity. Mark all clean sites available. In addition, if each of these four sites has exactly one incident open bond, the one pointing to $o$, then declare all four available. In this extra case the five sites form a single isolated open cross. The exterior neighbours of a cross have the parity of its centre, whereas all available sites have the parity of its leaves. In particular two distinct clusters supplying available sites in a fixed layout are nonadjacent. Indeed, any edge between them would have an endpoint of the centre parity, and such an endpoint could only be a cross centre, all of whose neighbours belong to the same cross.

Under a fixed layout the availability vectors of different blocks are independent because their sets of incident bonds are disjoint. Let $s=(1-p)^4$ and $w=[p(1-p)^3]^4$. The law on a single block is the product Bernoulli-$s$ law with mass $w$ moved from the all-zero to the all-one vector. Every nonempty proper increasing event therefore gains exactly $w$ in probability. Raising the parameter of four independent Bernoulli variables by $w/4$ raises the probability of any event by at most $w$, by the uniform coupling and a union bound. Here $s+w/4\le1$, as $w\le(1-s)^4$. Thus the availability law stochastically dominates the product Bernoulli-$(s+w/4)$ law and hence the product Bernoulli-$s_c$ law under our hypothesis. Strassen's stochastic domination theorem \cite{strassen} supplies a coupling supported on coordinatewise inclusion. Use its conditional kernel, given the availability vector, to sample the dominated four critical indicators. Average the kernel over permutations of the four coordinates to make it symmetric. An independent uniform ordering of each block's leaves and a fresh uniform seed implement the finite sampling equivariantly. For a fixed layout the ordering and sampling may be generated independently in each block from fresh marks at its central site. Specifically its four adjacent leaves can be ordered by independent continuous site marks, independently block by block since the leaf sets are disjoint. The fresh sampling coordinates are independent of these marks. All eight fields can be constructed as an equivariant finite family because the construction refers only to the centre and its four lattice neighbours. Each field separately is iid critical square site percolation on its own parity.

At an isolated seed, consider all four layouts on its parity and take one enclosing candidate circuit, using the same lexicographic rule. No global layout is selected. Critical annular crossing in any one fixed layout supplies the uniform lower bound on existence. The events for different scales and fixed origin still use disjoint annuli, since the extra marks and bonds are within bounded distance of the candidate frame. Increase the padding in the construction to ten lattice steps and use the union over the eight fields in the one-arm estimate defining the scales. The retained circuits have the same enclosure and separation properties. Distinct vertices on a circuit may now belong to one original open cross, and contracting the circuit simply joins all the clusters it touches. Every such original cluster is a singleton or a cross of diameter two, so distinct surviving circuits never touch the same original cluster. The nonadjacency established above ensures that the contraction identifies no adjacent vertices of $Q_p$. The polygonal separation proof and finite-block factor argument then apply. Strict enlargement follows by continuity, since $w>0$ at $p=1-s_c^{1/4}$.
\end{proof}
\endgroup

\par\FloatBarrier\Needspace{8\baselineskip}

\paragraph{Finite verification.} The accompanying Python script reconstructs the five-state matrix in Section~\ref{sec:sparse} by enumerating all permitted next bonds. It evaluates the characteristic polynomial at six integers and checks the positive-vector bound by integer arithmetic. For Section~\ref{sec:diagonal} it verifies the certified endpoint using exact rational arithmetic.

\par\FloatBarrier\Needspace{8\baselineskip}

\par\smallskip\noindent\textit{Provenance.} ChatGPT generated this proposed proof in response to questions posed by Jonathan Noel. The draft is offered for independent mathematical review.

\end{document}